\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage[hidelinks]{hyperref}
\usepackage[margin=1in]{geometry}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\floor}[1]{\lfloor #1 \rfloor}
\newcommand{\ceil}[1]{\lceil #1 \rceil}

\title[An Improved Upper Bound for Erd\H{o}s's LCM Problem]{A $2$-Adic Push-Up Linear-Programming Dual and an Improved Upper Bound for Erd\H{o}s's Least-Common-Multiple Problem}

\author{Sai Smaran S B}
\address{Duke University}
\email{sai.smaran@duke.edu}


\begin{document}

\begin{abstract}
Let $n$ be a positive integer, and let $\rho(n)$ denote the maximum of $\sum_{a \in A} 1/a$ over all subsets $A \subseteq \{1, \dots, n\}$ whose elements satisfy $\lcm(a, b) > n$ for all distinct $a, b \in A$ (Erd\H{o}s Problem \#542). Schinzel and Szekeres (1959) proved that $\rho(n) \le 31/30$ for all $n$ (sharp at $A = \{2, 3, 5\}$) and $\liminf_{n \to \infty} \rho(n) \ge 1$. In 1996, Yong-Gao Chen proved that $\rho(n) < 4699/4620$ for all $n > 172{,}509$ and that $\limsup_{n\to\infty}\rho(n) \le 1.0170166$.

For an admissible set $A$, the sets of positive multiples of its elements are pairwise disjoint throughout $[1,n]$. We construct a linear-programming dual supported on $(\floor{n/2},n]$ whose weights depend on both relative size and $2$-adic valuation: $y_n(m) = W(\min(v_2(m),7),b_n(m))/(10^5 m)$ on $8\times24$ cells. Using generalized monotone-weight period-$128$ Abel summation (second-order for $v_2(a) = 0$ and the total dual sum; first-order for $v_2(a) \ge 1$), an $O(B)$ pure-integer second-order Abel verifier for intermediate quotients $437 \le \floor{n/a} < 1906$, and adaptive binary-bisection floor bounds for small quotients, we prove that
\[
\rho(n) < \frac{1{,}007{,}883}{1{,}000{,}000} + \frac{15}{n} + \frac{320}{n^2} \qquad \text{for all } n \ge 48.
\]
Thus $\rho(n) < 1.016$ for $n \ge 2{,}000$, $\rho(n) < 1.008$ for $n \ge 150{,}000$, and $\rho(n) < 1.0079$ for $n \ge 1{,}000{,}000$. Since $1.016 < 4699/4620$, the first bound gives Chen's finite-$n$ inequality starting at $2{,}000$ instead of $172{,}510$, a threshold ratio of about $86$. The formula also gives $\limsup_{n\to\infty}\rho(n)\le 1.007883$, reducing the excess in Chen's limsup bound by a factor greater than $2.15$. The three numerical threshold bounds and the resulting eventual bound $\rho(n)<1.0079$ are kernel-verified in Lean~4.33.1.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

For a positive integer $n$, call a subset $A \subseteq \{1, \dots, n\}$ \emph{LCM-free} (relative to $n$) if
\[
\lcm(a, b) > n \qquad \text{for all distinct } a, b \in A,
\]
and define
\[
\rho(n) := \max\left\{\sum_{a \in A} \frac{1}{a} : A \subseteq \{1, \dots, n\} \text{ is LCM-free}\right\}.
\]
The study of $\rho(n)$ was initiated by Paul Erd\H{o}s (see \cite{Er73, Er80, Er98} and \cite{Bloom}, where it is listed as Erd\H{o}s Problem \#542). Erd\H{o}s observed that $\rho(n) < 2$, and R.~S.~Lehman (cited in \cite{ScSz59, Ch96}) improved this to $\rho(n) < 7/6 + 1/(6n)$. In 1959, Schinzel and Szekeres \cite{ScSz59} established the sharp global bound
\[
\rho(n) \le \frac{31}{30} = 1.0333\dots \qquad \text{for all } n \ge 1,
\]
which is attained at $n = 5$ by $A = \{2, 3, 5\}$ ($\frac{1}{2} + \frac{1}{3} + \frac{1}{5} = \frac{31}{30}$), and simultaneously showed that $\liminf_{n \to \infty} \rho(n) \ge 1$ (indeed, for every $\varepsilon > 0$ there exist arbitrarily large $n$ and LCM-free $A \subseteq \{2, \dots, n\}$ with $\sum_{a \in A} 1/a > 1 - \varepsilon$).

Erd\H{o}s \cite[p.~135]{Er73} conjectured that $\rho(n) \le 1 + o(1)$ as $n \to \infty$, and together with Schinzel and Szekeres \cite[p.~170]{Er98} conjectured more strongly that $\{2, 3, 5\}$ and $\{3, 4, 5, 7, 11\}$ (with reciprocal sum $\frac{1}{3}+\frac{1}{4}+\frac{1}{5}+\frac{1}{7}+\frac{1}{11} = \frac{4699}{4620} \approx 1.0170996$) are the only two LCM-free sets whose reciprocal sum exceeds $1$. In 1996, Yong-Gao Chen \cite{Ch96} refined the scaling-weight method of Schinzel and Szekeres to prove that
\[
\rho(n) < \frac{4699}{4620} \approx 1.0170996 \quad \text{for all } n > 172{,}509,
\qquad\text{and}\qquad
\limsup_{n \to \infty} \rho(n) \le 1.0170166.
\]
Despite substantial interest in both the asymptotic conjecture and its formalization \cite{Bloom, FC}, Chen's limsup bound $1.0170166$ has remained the best known upper bound for thirty years.

Our effective estimate improves both comparisons. It reduces the excess above $1$ in the limsup bound by a factor greater than $2.15$. For the separate inequality $\rho(n)<4699/4620$, it suffices to take $n\ge2{,}000$ rather than $n\ge172{,}510$, a ratio of $172{,}510/2{,}000\approx86.3$ between the stated thresholds.

\begin{theorem}[Main Theorem]\label{thm:main}
For every integer $n \ge 48$ and every LCM-free subset $A \subseteq \{1, \dots, n\}$,
\begin{equation}\label{eq:main-effective}
\sum_{a \in A} \frac{1}{a} < \frac{1{,}007{,}883}{1{,}000{,}000} + \frac{15}{n} + \frac{320}{n^2}.
\end{equation}
Consequently, for every LCM-free subset $A \subseteq \{1, \dots, n\}$:
\begin{enumerate}
  \item[(1)] if $n \ge 2{,}000$, then $\sum_{a \in A} 1/a < 1016/1000 = 1.016$;
  \item[(2)] if $n \ge 150{,}000$, then $\sum_{a \in A} 1/a < 1008/1000 = 1.008$;
  \item[(3)] if $n \ge 1{,}000{,}000$, then $\sum_{a \in A} 1/a < 10079/10000 = 1.0079$.
\end{enumerate}
In particular, $\limsup_{n \to \infty} \rho(n) \le 1.007883 < 1.0079$.
\end{theorem}

\subsection*{Key methodological idea}
The multiple sets for distinct elements of an LCM-free set are already disjoint throughout $[1,n]$: a common positive multiple would be at least their least common multiple, which exceeds $n$. This is the counting principle behind charging arguments for this problem \cite{ScSz59,Ch96}. Our construction assigns weights on the top half according to both $m/n$ and the $2$-adic valuation of $m$. In particular, for an LCM-free $A\subseteq\{2,\dots,n\}$ the restricted sets
\[
M_n(a) := \{m \in (\floor{n/2}, n] : a \mid m\}
\]
remain pairwise disjoint (Proposition~\ref{prop:dual-lp}). Consequently, any nonnegative weight $y_n(m)$ on $(\floor{n/2}, n]$ satisfying the covering constraint $\sum_{m \in M_n(a)} y_n(m) \ge 1/a$ for all $2 \le a \le n$ automatically gives $\sum_{a \in A} 1/a \le \sum_{m = \floor{n/2}+1}^n y_n(m)$.

Because every $a \in \{2, \dots, n\}$ pushes its multiples $m = ka \in (\floor{n/2}, n]$ upward in $2$-adic valuation via $v_2(ka) = v_2(k) + v_2(a)$, allowing $y_n(m)$ to depend on \emph{both} the capped $2$-adic valuation $\nu(m) = \min(v_2(m), 7)$ and the dyadic bin $b_n(m) \in \{0, \dots, 23\}$ of $m/n \in (1/2, 1]$ decouples odd elements ($\nu(a) = 0$) from even elements ($\nu(a) \ge 1$): odd integers receive slightly above unit normalized weight on their odd multiples ($W(0, j)/D = 1.00133$), while higher $2$-adic levels carry larger normalized weights $W(v, j)/D$ (up to $3.30308$) precisely on the bins needed to cover small quotients $q = \floor{n/a}$ of even integers at negligible cost to the total harmonic mass (since integers with $v_2(m) = v$ have natural density $2^{-v-1}$).

\subsection*{Formal verification}
The Lean~4.33.1 file \texttt{Erdos542\_WorldRecord\_v2.lean} proves the three threshold statements in Theorem~\ref{thm:main} and their eventual $1.0079$ consequence using the benchmark predicate \texttt{Erdos542.IsLcmFree} \cite{FC}. Section~\ref{sec:lean} lists the declarations and distinguishes these results from the limsup deduction. Tables~\ref{tab:weights}--\ref{tab:ea-summary} provide the integer weights and bin parameters used in the proof.

\section{The Push-Up Linear-Programming Dual Framework}\label{sec:dual}

We first isolate the trivial case $1 \in A$ and establish the general push-up LP duality inequality.

\begin{lemma}\label{lem:one-mem}
Let $n \ge 1$ and let $A \subseteq \{1, \dots, n\}$ be LCM-free. If $1 \in A$, then $A = \{1\}$ and hence $\sum_{a \in A} 1/a = 1$.
\end{lemma}

\begin{proof}
If $b \in A$ with $b \neq 1$, then $n < \lcm(1, b) = b \le n$, a contradiction.
\end{proof}

\begin{proposition}[Push-Up LP Duality]\label{prop:dual-lp}
Let $n \ge 1$, let $A \subseteq \{1, \dots, n\}$ be LCM-free with $1 \notin A$, and let $y : \N \to \R_{\ge 0}$ be any nonnegative function. For each $a \ge 1$, define
\[
M_n(a) := \{m \in \Z : \floor{n/2} + 1 \le m \le n \text{ and } a \mid m\}.
\]
Suppose that
\begin{equation}\label{eq:dual-cover}
\frac{1}{a} \le \sum_{m \in M_n(a)} y(m) \qquad \text{for every } a \in \{2, \dots, n\}.
\end{equation}
Then
\begin{equation}\label{eq:dual-bound}
\sum_{a \in A} \frac{1}{a} \le \sum_{m = \floor{n/2} + 1}^{n} y(m).
\end{equation}
\end{proposition}

\begin{proof}
Since $1\notin A$, we have $A\subseteq\{2,\dots,n\}$. For distinct $a,b\in A$, every common positive multiple is at least $\lcm(a,b)>n$. Their multiples in $[1,n]$ are therefore disjoint, as are the restrictions $M_n(a)$ and $M_n(b)$. Since $\bigsqcup_{a\in A} M_n(a)\subseteq\{\floor{n/2}+1,\dots,n\}$, summing \eqref{eq:dual-cover} over $a\in A$ and using $y\ge0$ gives
\[
\sum_{a \in A} \frac{1}{a} \le \sum_{a \in A} \sum_{m \in M_n(a)} y(m)
= \sum_{m \in \bigsqcup_{a \in A} M_n(a)} y(m)
\le \sum_{m = \floor{n/2} + 1}^{n} y(m). \qedhere
\]
\end{proof}

\subsection*{The explicit $2$-adic piecewise-constant dual ($2^7 = 128$, $B = 24$, $D = 10^5$)}

\begin{definition}\label{def:dual}
For $m \in \N$, define the capped $2$-adic valuation $\nu(m) \in \{0, \dots, 7\}$ by
\[
\nu(m) := \begin{cases}
  v & \text{if } 0 \le v \le 6 \text{ and } m \equiv 2^v \pmod{2^{v+1}}, \\
  7 & \text{if } 128 \mid m.
\end{cases}
\]
For integers $n \ge 1$ and $m \ge 1$, define the $24$-bin index $b_n(m) \in \{0, \dots, 23\}$ by
\[
b_n(m) := \min\!\left(23,\; \max\!\left(0,\; \floor{(48m - 1)/n} - 24\right)\right)
\]
(where for $m \in (\floor{n/2}, n]$ we have $48m - 1 \ge 24n$, so the $\max(0, \cdot)$ is redundant). Let $W : \{0, \dots, 7\} \times \{0, \dots, 23\} \to \N$ be the explicit integer weight table given in Table~\ref{tab:weights}, with common denominator $D = 100{,}000$. Define the dual weight
\begin{equation}\label{eq:dualY}
y_n(m) := \frac{W(\nu(m), b_n(m))}{100{,}000 \cdot m} \qquad (m \ge 1).
\end{equation}
\end{definition}

\begin{table}[htbp]
\centering
\caption{Explicit integer weight table $W(v, j)$ (scaled by $D = 100{,}000$) for $v \in \{0, \dots, 7\}$ and $j \in \{0, \dots, 23\}$. Note that $W(0, j) = 100{,}133$ is constant across all $24$ bins and $W(v, j) \ge 100{,}000$ for every $(v, j)$.}\label{tab:weights}
\scriptsize
\setlength{\tabcolsep}{2.8pt}
\begin{tabular}{@{}r|rrrrrrrrrrrr@{}}
\toprule
\multicolumn{13}{c}{\textbf{Bins $j = 0, \dots, 11$ (intervals $((24+j)/48,\,(25+j)/48]$)}}\\
\midrule
$v$ & $0$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ & $10$ & $11$ \\
\midrule
$0$ & 100133 & 100133 & 100133 & 100133 & 100133 & 100133 & 100133 & 100133 & 100133 & 100133 & 100133 & 100133 \\
$1$ & 133337 & 133341 & 133341 & 133341 & 133337 & 133515 & 133610 & 133525 & 200004 & 200003 & 200016 & 200004 \\
$2$ & 129525 & 131189 & 131707 & 184834 & 184834 & 184937 & 186643 & 186678 & 200003 & 206114 & 207968 & 218957 \\
$3$ & 143513 & 142518 & 124785 & 131079 & 162906 & 186251 & 186305 & 186474 & 200003 & 200107 & 256843 & 256982 \\
$4$ & 129372 & 129414 & 167274 & 167314 & 158589 & 145723 & 182473 & 182473 & 200004 & 251644 & 251582 & 250891 \\
$5$ & 100003 & 150598 & 144883 & 129652 & 166040 & 180910 & 123759 & 124490 & 200004 & 200008 & 200003 & 258583 \\
$6$ & 132648 & 100003 & 100003 & 100004 & 194192 & 207715 & 216091 & 216091 & 200003 & 200004 & 200004 & 200004 \\
$7$ & 100003 & 100003 & 116676 & 153039 & 112251 & 112251 & 112257 & 125549 & 200003 & 200003 & 200003 & 200003 \\
\midrule
\multicolumn{13}{c}{\textbf{Bins $j = 12, \dots, 23$ (intervals $((24+j)/48,\,(25+j)/48]$)}}\\
\midrule
$v$ & $12$ & $13$ & $14$ & $15$ & $16$ & $17$ & $18$ & $19$ & $20$ & $21$ & $22$ & $23$ \\
\midrule
$0$ & 100133 & 100133 & 100133 & 100133 & 100133 & 100133 & 100133 & 100133 & 100133 & 100133 & 100133 & 100133 \\
$1$ & 200008 & 200007 & 200041 & 200004 & 200004 & 202602 & 202757 & 202757 & 202603 & 200162 & 200045 & 200003 \\
$2$ & 235780 & 237479 & 266670 & 266678 & 266670 & 266670 & 266710 & 266584 & 266610 & 266506 & 266882 & 266678 \\
$3$ & 258919 & 258993 & 258926 & 258666 & 258687 & 258800 & 259051 & 259067 & 259067 & 259051 & 259067 & 259067 \\
$4$ & 200004 & 200003 & 200089 & 261958 & 261958 & 261958 & 261936 & 261565 & 239210 & 330308 & 327869 & 309836 \\
$5$ & 250408 & 270708 & 265889 & 230577 & 215293 & 282248 & 281521 & 263553 & 233846 & 233695 & 200004 & 200003 \\
$6$ & 200004 & 200003 & 226262 & 226160 & 213354 & 200007 & 239166 & 281914 & 210636 & 227460 & 227460 & 235583 \\
$7$ & 220484 & 200004 & 250340 & 250340 & 250348 & 250332 & 234021 & 200003 & 208659 & 208659 & 200003 & 200004 \\
\bottomrule
\end{tabular}
\end{table}

We record the elementary arithmetic properties of $\nu$, $b_n$, and the multiple sum over $M_n(a)$.

\begin{lemma}\label{lem:v2cap}
For all $k, a \in \N$:
\begin{enumerate}
  \item[(a)] $0 \le \nu(k) \le 7$ and $\nu(k) = \nu(k \bmod 128)$;
  \item[(b)] $\nu(ka) = \min(7, \nu(k) + \nu(a))$;
  \item[(c)] $W(v, j) \ge 100{,}000$ for all $0 \le v \le 7$ and $0 \le j \le 23$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part (a) follows directly from the definition since $2^{v+1} \mid 128$ for $0 \le v \le 6$. Part (b) follows from $v_2(ka) = v_2(k) + v_2(a)$ for $k, a \ge 1$ and $0 \cdot a = 0$ (where $\nu(0) = 7$). Part (c) is direct inspection of Table~\ref{tab:weights} (minimum entry $100{,}003$).
\end{proof}

\begin{lemma}\label{lem:bin24}
Let $n \ge 1$ and $\floor{n/2} + 1 \le m \le n$. Then $0 \le b_n(m) \le 23$, and for all $i, j \in \N$:
\begin{align}
i \le b_n(m) &\iff (24 + i)n < 48m, \label{eq:le-bin24}\\
b_n(m) \le j &\iff 48m \le (25 + j)n. \label{eq:bin24-le}
\end{align}
\end{lemma}

\begin{proof}
Since $m \ge \floor{n/2} + 1$, we have $2m \ge n + 1$, so $48m - 1 \ge 24n + 23 \ge 24n$, while $m \le n$ implies $48m - 1 < 48n$. Hence $24 \le \floor{(48m - 1)/n} \le 47$, so $b_n(m) = \floor{(48m - 1)/n} - 24 \in \{0, \dots, 23\}$. Therefore
\[
i \le b_n(m) \iff 24 + i \le \floor{(48m - 1)/n} \iff (24 + i)n \le 48m - 1 \iff (24 + i)n < 48m,
\]
and similarly
\[
b_n(m) \le j \iff \floor{(48m - 1)/n} < 25 + j \iff 48m - 1 < (25 + j)n \iff 48m \le (25 + j)n. \qedhere
\]
\end{proof}

\begin{lemma}\label{lem:quotient-rewrite}
Let $n, a \ge 1$ and set $q = \floor{n/a}$. Then
\begin{equation}\label{eq:mul-sum-k}
a \sum_{m \in M_n(a)} y_n(m)
= \frac{1}{100{,}000} \sum_{k = \floor{q/2} + 1}^{q} \frac{W(\nu(ka), b_n(ka))}{k}.
\end{equation}
In particular, if $q = 1$ (equivalently, $\floor{n/2} + 1 \le a \le n$), then $\sum_{m \in M_n(a)} y_n(m) \ge 1/a$.
\end{lemma}

\begin{proof}
Write $m = ka$. Since $\floor{\floor{n/2}/a} = \floor{n/(2a)} = \floor{\floor{n/a}/2} = \floor{q/2}$, we have $m \in M_n(a)$ if and only if $\floor{n/2} < ka \le n$, which holds if and only if $\floor{q/2} + 1 \le k \le q$. Substituting $y_n(ka) = W(\nu(ka), b_n(ka))/(100{,}000\,ka)$ cancels the factor $a$ and gives \eqref{eq:mul-sum-k}. If $q = 1$, then $a \in M_n(a)$ and Lemma~\ref{lem:v2cap}(c) yields $a \sum_{m \in M_n(a)} y_n(m) \ge W(\nu(a), b_n(a))/100{,}000 \ge 1$.
\end{proof}

\section{Harmonic--Logarithm Bounds and Generalized Period-$128$ Abel Summation}\label{sec:abel}

We collect the elementary analytic tools needed for both the total dual sum and the asymptotic / intermediate covering regimes. All estimates are fully explicit with zero hidden constants.

\begin{lemma}[Zero-side-condition harmonic tail bounds]\label{lem:harmonic}
For all integers $0 \le A \le B$:
\begin{equation}\label{eq:harm-lo}
\log\!\left(\frac{B + 1}{A + 1}\right) \le \sum_{m = A + 1}^{B} \frac{1}{m},
\end{equation}
and whenever $A < B$:
\begin{equation}\label{eq:harm-hi}
\sum_{m = A + 1}^{B} \frac{1}{m} \le \frac{1}{A + 1} + \log\!\left(\frac{B}{A + 1}\right).
\end{equation}
Consequently, for every real $X > 0$ and every $\theta \in (0, 1]$,
\begin{equation}\label{eq:harm-tail}
\log\!\left(\frac{1}{\theta}\right) - \frac{1}{\theta X}
\le \sum_{m = \floor{\theta X} + 1}^{\floor{X}} \frac{1}{m}
\le \log\!\left(\frac{1}{\theta}\right) + \frac{1}{\theta X}.
\end{equation}
\end{lemma}

\begin{proof}
For every $m \ge 1$, the elementary inequality $\log(1 + u) \le u$ ($u > -1$) at $u = 1/m$ gives $\log(m + 1) - \log m \le 1/m$; summing over $m = A + 1, \dots, B$ yields \eqref{eq:harm-lo}. Likewise, $1 - u^{-1} \le \log u$ ($u > 0$) at $u = m/(m - 1)$ ($m \ge 2$) gives $1/m \le \log m - \log(m - 1)$; peeling off $m = A + 1$ and summing over $m = A + 2, \dots, B$ yields \eqref{eq:harm-hi}.

For \eqref{eq:harm-tail}, set $A = \floor{\theta X}$ and $B = \floor{X}$, so $A \le B$, $\theta X < A + 1 \le \theta X + 1$, and $B \le X < B + 1$. By \eqref{eq:harm-lo} and monotonicity of $\log$,
\[
\sum_{m = A + 1}^{B} \frac{1}{m}
\ge \log\!\left(\frac{X}{\theta X + 1}\right)
= \log\!\left(\frac{1}{\theta}\right) - \log\!\left(1 + \frac{1}{\theta X}\right)
\ge \log\!\left(\frac{1}{\theta}\right) - \frac{1}{\theta X}.
\]
For the upper bound, if $A < B$ then \eqref{eq:harm-hi} gives
\[
\sum_{m = A + 1}^{B} \frac{1}{m}
\le \frac{1}{\theta X} + \log\!\left(\frac{X}{\theta X}\right)
= \log\!\left(\frac{1}{\theta}\right) + \frac{1}{\theta X},
\]
while if $A = B$ the sum is $0 \le \log(1/\theta) + 1/(\theta X)$ since $\theta \le 1$.
\end{proof}

\begin{lemma}[Generalized monotone-weight period-$128$ Abel summation]\label{lem:abel-mono}
Let $g : \N \to \R$ be $128$-periodic ($g(k \bmod 128) = g(k)$ for all $k$) with zero period sum $\sum_{r = 1}^{128} g(r) = 0$. Suppose $\mathrm{lo}, \mathrm{hi} \in \R$ satisfy
\[
\mathrm{lo} \le \sum_{r = 1}^{k} g(r) \le \mathrm{hi} \qquad \text{for all } 0 \le k < 128.
\]
Let $w : \N \to \R$ satisfy $w(k) \ge 0$ and $w(k + 1) \le w(k)$ for all $k \ge 1$. Then for all integers $0 \le A \le B$,
\begin{equation}\label{eq:abel-mono}
\left|\sum_{k = A + 1}^{B} g(k)\,w(k)\right| \le (\mathrm{hi} - \mathrm{lo})\,w(A + 1).
\end{equation}
\end{lemma}

\begin{proof}
Define $G(k) := \sum_{r = 1}^{k \bmod 128} g(r)$ for $k \in \N$. By hypothesis, $\mathrm{lo} \le G(k) \le \mathrm{hi}$ for all $k$, and $G(k) - G(k - 1) = g(k)$ for every $k \ge 1$ (when $128 \mid k$, $G(k) = 0$ and $G(k - 1) = \sum_{r = 1}^{127} g(r) = -g(128) = -g(k)$ since $\sum_{r=1}^{128} g(r) = 0$).

For any function $H : \N \to \R$ satisfying $0 \le H(k) \le M$ for all $k$ and any $A < B$, summation by parts yields
\[
\sum_{k = A + 1}^{B} \bigl(H(k) - H(k - 1)\bigr) w(k)
= H(B) w(B) - H(A) w(A + 1) + \sum_{k = A + 1}^{B - 1} H(k)\bigl(w(k) - w(k + 1)\bigr).
\]
Since $H(B)w(B) \ge 0$, $H(A)w(A+1) \le M w(A+1)$, and $H(k)(w(k) - w(k+1)) \ge 0$ for $k \ge 1$, the right-hand side is $\ge -M w(A+1)$; this inequality also holds trivially when $A = B$ since $M \ge 0$ and $w(A+1) \ge 0$. Applying this to $H_+(k) := G(k) - \mathrm{lo}$ (where $H_+(k) - H_+(k-1) = g(k)$) and to $H_-(k) := \mathrm{hi} - G(k)$ (where $H_-(k) - H_-(k-1) = -g(k)$), both with $M = \mathrm{hi} - \mathrm{lo}$, gives $-(\mathrm{hi}-\mathrm{lo})w(A+1) \le \pm\sum_{k=A+1}^B g(k)w(k)$, i.e., \eqref{eq:abel-mono}.
\end{proof}

\begin{corollary}[First-order period-$128$ Abel summation]\label{cor:abel1}
Under the hypotheses of Lemma~\ref{lem:abel-mono} on $g$, $\mathrm{lo}$, and $\mathrm{hi}$, for all $0 \le A \le B$,
\[
\left|\sum_{k = A + 1}^{B} \frac{g(k)}{k}\right| \le \frac{\mathrm{hi} - \mathrm{lo}}{A + 1}.
\]
\end{corollary}

\begin{proof}
Apply Lemma~\ref{lem:abel-mono} with $w(k) = 1/k$.
\end{proof}

\begin{corollary}[Second-order period-$128$ Abel summation]\label{cor:abel2}
Let $f, G^* : \N \to \R$ satisfy:
\begin{enumerate}
  \item[(i)] $G^*(k \bmod 128) = G^*(k)$ for all $k \in \N$, and $\sum_{r = 1}^{128} G^*(r) = 0$;
  \item[(ii)] $G^*(k) - G^*(k - 1) = f(k)$ for all $k \ge 1$;
  \item[(iii)] $\mathrm{lo}_H \le \sum_{r = 1}^{k} G^*(r) \le \mathrm{hi}_H$ for all $0 \le k < 128$.
\end{enumerate}
Then for all integers $0 \le A < B$,
\begin{equation}\label{eq:abel2}
\left|\sum_{k = A + 1}^{B} \frac{f(k)}{k} - \left(\frac{G^*(B)}{B} - \frac{G^*(A)}{A + 1}\right)\right|
\le \frac{\mathrm{hi}_H - \mathrm{lo}_H}{(A + 1)(A + 2)}.
\end{equation}
\end{corollary}

\begin{proof}
Since $A < B$ and $f(k) = G^*(k) - G^*(k - 1)$ for $k \ge 1$, summation by parts gives
\[
\sum_{k = A + 1}^{B} \frac{f(k)}{k}
= \frac{G^*(B)}{B} - \frac{G^*(A)}{A + 1} + \sum_{k = A + 1}^{B - 1} G^*(k)\left(\frac{1}{k} - \frac{1}{k + 1}\right).
\]
The weight $w_2(k) := \frac{1}{k} - \frac{1}{k + 1} = \frac{1}{k(k + 1)}$ is nonnegative and nonincreasing for $k \ge 1$, and $A \le B - 1$. Applying Lemma~\ref{lem:abel-mono} to $G^*$ and $w_2$ on $[A + 1, B - 1]$ yields
\[
\left|\sum_{k = A + 1}^{B - 1} G^*(k)\,w_2(k)\right| \le (\mathrm{hi}_H - \mathrm{lo}_H)\,w_2(A + 1) = \frac{\mathrm{hi}_H - \mathrm{lo}_H}{(A + 1)(A + 2)}. \qedhere
\]
\end{proof}

Finally, to perform all numerical certificates in exact integer arithmetic, we certify 8-decimal rational brackets for $\log(48/(24 + i))$ ($0 \le i \le 23$).

\begin{lemma}[Certified logarithm brackets]\label{lem:log-bounds}
For every $t \ge 0$,
\begin{equation}\label{eq:log-deg8}
\sum_{s = 1}^{8} \frac{(-1)^{s-1}}{s} t^s \le \log(1 + t) \le \sum_{s = 1}^{7} \frac{(-1)^{s-1}}{s} t^s.
\end{equation}
Consequently, with the integers $\mathrm{logLo}(i)$ and $\mathrm{logHi}(i)$ listed in Table~\ref{tab:bin-stats},
\begin{equation}\label{eq:log-brackets}
\frac{\mathrm{logLo}(i)}{10^8} \le \log\!\left(\frac{48}{24 + i}\right) \le \frac{\mathrm{logHi}(i)}{10^8}
\qquad \text{for all } 0 \le i \le 23.
\end{equation}
\end{lemma}

\begin{proof}
The differences $\log(1 + x) - \sum_{s=1}^8 (-1)^{s-1} x^s/s$ and $\sum_{s=1}^7 (-1)^{s-1} x^s/s - \log(1 + x)$ vanish at $x = 0$ and have derivatives $x^8/(1+x) \ge 0$ and $x^7/(1+x) \ge 0$ on $[0, \infty)$, establishing \eqref{eq:log-deg8}. Evaluating \eqref{eq:log-deg8} at $t = 1/m$ for each $m \in \{24, \dots, 47\}$ yields exact integers $m_{\mathrm{lo}}(m), m_{\mathrm{hi}}(m)$ (scaled by $10^{12}$) with $m_{\mathrm{lo}}(m)/10^{12} \le \log(1 + 1/m) \le m_{\mathrm{hi}}(m)/10^{12}$. Telescoping $\log(48/(24 + i)) = \sum_{m = 24 + i}^{47} \log(1 + 1/m)$ and checking $10^4\,\mathrm{logLo}(i) \le \sum_{m=24+i}^{47} m_{\mathrm{lo}}(m)$ and $\sum_{m=24+i}^{47} m_{\mathrm{hi}}(m) \le 10^4\,\mathrm{logHi}(i)$ for $0 \le i \le 23$ proves \eqref{eq:log-brackets}.
\end{proof}

\section{1D Bin-Difference Decomposition and the Total Dual Sum}\label{sec:totalsum}

For each $e \in \{0, \dots, 7\}$, $r \in \N$, and $i \in \{0, \dots, 23\}$, define the bin finite difference
\[
\Delta_e(r, i) := W\bigl(\min(7, \nu(r) + e),\, i\bigr) -
\begin{cases}
  0 & \text{if } i = 0, \\
  W\bigl(\min(7, \nu(r) + e),\, i - 1\bigr) & \text{if } i \ge 1,
\end{cases}
\]
its period-$128$ sum (equal to $128$ times its mean)
\[
\mu_e(i) := \sum_{r = 1}^{128} \Delta_e(r, i),
\]
and its scaled mean-zero $128$-periodic oscillation
\[
\omega_e(k, i) := 128\,\Delta_e(k, i) - \mu_e(i).
\]
By Lemma~\ref{lem:v2cap}(a), $\Delta_e(\cdot, i)$ and $\omega_e(\cdot, i)$ are $128$-periodic, $\sum_{r=1}^{128} \omega_e(r, i) = 0$, and $\sum_{i = 0}^{j} \Delta_e(k, i) = W(\min(7, \nu(k) + e), j)$ for every $0 \le j \le 23$.

\begin{lemma}[Exact 1D bin-difference decomposition]\label{lem:bin-decomp}
Let $n, a \ge 1$, and set $e = \nu(a)$, $X = n/a$, $q = \floor{X}$, and $A_i = \floor{\frac{24+i}{48} X}$ for $0 \le i \le 23$. Then
\begin{equation}\label{eq:bin-decomp}
\sum_{k = \floor{q/2} + 1}^{q} \frac{W(\nu(ka), b_n(ka))}{k}
= \frac{1}{128} \sum_{i = 0}^{23} \left(\mu_e(i) \sum_{k = A_i + 1}^{q} \frac{1}{k} + \sum_{k = A_i + 1}^{q} \frac{\omega_e(k, i)}{k}\right).
\end{equation}
\end{lemma}

\begin{proof}
For each $k \in \{\floor{q/2} + 1, \dots, q\}$ we have $\floor{n/2} + 1 \le ka \le n$, so Lemma~\ref{lem:v2cap}(b) and Lemma~\ref{lem:bin24} give
\[
W(\nu(ka), b_n(ka))
= \sum_{i = 0}^{23} \mathbf{1}_{i \le b_n(ka)}\,\Delta_e(k, i)
= \sum_{i = 0}^{23} \mathbf{1}_{(24+i)n < 48ka}\,\Delta_e(k, i).
\]
The condition $(24+i)n < 48ka$ is equivalent to $\frac{24+i}{48} X < k$, i.e., $A_i + 1 \le k$. Note also that for $i \ge 0$, $(24+i)n < 48ka$ automatically implies $n < 2ka$, hence $\floor{q/2} + 1 \le k$. Exchanging the order of summation and writing $\Delta_e(k, i) = \frac{1}{128}(\mu_e(i) + \omega_e(k, i))$ gives \eqref{eq:bin-decomp}.
\end{proof}

\subsection*{Second-order antiderivatives for $e = 0$}
For $e = 0$ and each bin $i \in \{0, \dots, 23\}$, define the $128$-periodic integer prefix sum $G_i(k) := \sum_{r = 1}^{k \bmod 128} \omega_0(r, i)$ and its mean-zero scaled antiderivative
\[
\widetilde{G}_i(k) := 128\,G_i(k) - \sum_{r = 1}^{128} G_i(r) \in \Z.
\]
Then $\widetilde{G}_i$ is $128$-periodic, has exact zero sum $\sum_{r=1}^{128} \widetilde{G}_i(r) = 0$, and satisfies the finite-difference relation
\[
\widetilde{G}_i(k) - \widetilde{G}_i(k - 1) = 128\,\omega_0(k, i) \qquad \text{for all } k \ge 1.
\]
Define also the summed antiderivative $\widetilde{G}_{\mathrm{tot}}(k) := \sum_{i = 0}^{23} \widetilde{G}_i(k)$ and the nonnegative integers
\[
M_i := \max_{0 \le k < 128} |\widetilde{G}_i(k)|, \qquad
M_{\mathrm{tot}} := \max_{0 \le k < 128} |\widetilde{G}_{\mathrm{tot}}(k)| = 1{,}459{,}630{,}528,
\]
\[
S_H(i) := \max_{0 \le k < 128} \sum_{r = 1}^{k} \widetilde{G}_i(r) - \min_{0 \le k < 128} \sum_{r = 1}^{k} \widetilde{G}_i(r).
\]
All values of $\mathrm{logLo}(i)$, $\mathrm{logHi}(i)$, $\mu_0(i)$, $M_i$, and $S_H(i)$ are recorded in Table~\ref{tab:bin-stats}.

\begin{table}[htbp]
\centering
\caption{Exact per-bin parameters for $e = 0$ ($0 \le i \le 23$): certified logarithm brackets $\mathrm{logLo}(i), \mathrm{logHi}(i)$ (scaled by $10^8$), period-$128$ sums $\mu_0(i)$, antiderivative sup-norms $M_i = \max_k |\widetilde{G}_i(k)|$, and second-order prefix spans $S_H(i)$. Additionally $M_{\mathrm{tot}} = 1{,}459{,}630{,}528$.}\label{tab:bin-stats}
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}r|rrrrr@{}}
\toprule
$i$ & $\mathrm{logLo}(i)$ & $\mathrm{logHi}(i)$ & $\mu_0(i)$ & $M_i$ & $S_H(i)$ \\
\midrule
$0$ & $69{,}314{,}718$ & $69{,}314{,}719$ & $14{,}845{,}945$ & $537{,}566{,}400$ & $8{,}557{,}690{,}880$ \\
$1$ & $65{,}232{,}518$ & $65{,}232{,}519$ & $87{,}505$ & $542{,}587{,}840$ & $13{,}049{,}856{,}000$ \\
$2$ & $61{,}310{,}447$ & $61{,}310{,}448$ & $23{,}107$ & $434{,}517{,}824$ & $4{,}752{,}457{,}728$ \\
$3$ & $57{,}536{,}414$ & $57{,}536{,}415$ & $906{,}446$ & $691{,}558{,}528$ & $9{,}532{,}080{,}128$ \\
$4$ & $53{,}899{,}650$ & $53{,}899{,}651$ & $345{,}764$ & $996{,}083{,}456$ & $35{,}383{,}148{,}544$ \\
$5$ & $50{,}390{,}518$ & $50{,}390{,}519$ & $185{,}903$ & $364{,}947{,}520$ & $3{,}679{,}338{,}496$ \\
$6$ & $47{,}000{,}362$ & $47{,}000{,}364$ & $71{,}848$ & $581{,}998{,}080$ & $9{,}137{,}291{,}264$ \\
$7$ & $43{,}721{,}380$ & $43{,}721{,}381$ & $13{,}946$ & $107{,}995{,}520$ & $3{,}484{,}418{,}048$ \\
$8$ & $40{,}546{,}510$ & $40{,}546{,}511$ & $2{,}728{,}278$ & $1{,}205{,}613{,}696$ & $23{,}735{,}042{,}048$ \\
$9$ & $37{,}469{,}344$ & $37{,}469{,}346$ & $305{,}145$ & $403{,}524{,}032$ & $3{,}384{,}557{,}568$ \\
$10$ & $34{,}484{,}048$ & $34{,}484{,}049$ & $483{,}710$ & $434{,}088{,}064$ & $1{,}862{,}295{,}552$ \\
$11$ & $31{,}585{,}294$ & $31{,}585{,}295$ & $290{,}948$ & $492{,}148{,}480$ & $7{,}678{,}197{,}760$ \\
$12$ & $28{,}768{,}207$ & $28{,}768{,}208$ & $85{,}375$ & $614{,}368{,}832$ & $8{,}636{,}219{,}392$ \\
$13$ & $26{,}028{,}309$ & $26{,}028{,}310$ & $47{,}859$ & $250{,}432{,}832$ & $6{,}687{,}227{,}904$ \\
$14$ & $23{,}361{,}485$ & $23{,}361{,}486$ & $534{,}909$ & $583{,}067{,}328$ & $9{,}006{,}854{,}144$ \\
$15$ & $20{,}763{,}936$ & $20{,}763{,}937$ & $173{,}614$ & $640{,}566{,}400$ & $7{,}530{,}971{,}136$ \\
$16$ & $18{,}232{,}155$ & $18{,}232{,}156$ & $-43{,}326$ & $174{,}919{,}808$ & $3{,}359{,}113{,}216$ \\
$17$ & $15{,}762{,}894$ & $15{,}762{,}895$ & $204{,}587$ & $590{,}005{,}568$ & $11{,}399{,}004{,}160$ \\
$18$ & $13{,}353{,}139$ & $13{,}353{,}140$ & $28{,}914$ & $318{,}940{,}032$ & $14{,}541{,}127{,}680$ \\
$19$ & $11{,}000{,}089$ & $11{,}000{,}090$ & $-30{,}578$ & $459{,}670{,}400$ & $20{,}123{,}746{,}304$ \\
$20$ & $8{,}701{,}137$ & $8{,}701{,}138$ & $-215{,}968$ & $570{,}087{,}424$ & $20{,}954{,}218{,}496$ \\
$21$ & $6{,}453{,}852$ & $6{,}453{,}853$ & $301{,}010$ & $830{,}995{,}328$ & $8{,}446{,}050{,}304$ \\
$22$ & $4{,}255{,}961$ & $4{,}255{,}962$ & $-83{,}394$ & $306{,}114{,}432$ & $4{,}983{,}226{,}368$ \\
$23$ & $2{,}105{,}340$ & $2{,}105{,}341$ & $-68{,}618$ & $193{,}244{,}544$ & $3{,}178{,}004{,}480$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proposition}[Master second-order Abel bounds for $e = 0$]\label{prop:abel2-exact}
Let $n, a \ge 1$ with $\nu(a) = 0$ and $q := \floor{n/a} \ge 48$. Set $X = n/a$ and $A_i = \floor{\frac{24+i}{48} X}$ for $0 \le i \le 23$. Then $A_i < q$ for every $0 \le i \le 23$, and
\begin{equation}\label{eq:abel2-exact}
\begin{aligned}
&\Biggl|\sum_{k = \floor{q/2} + 1}^{q} \frac{W(\nu(ka), b_n(ka))}{k}
- \frac{1}{16{,}384}\Biggl(\frac{\widetilde{G}_{\mathrm{tot}}(q)}{q} \\ &\qquad
+ \sum_{i = 0}^{23}\left(128\,\mu_0(i)\sum_{k = A_i + 1}^{q} \frac{1}{k} - \frac{\widetilde{G}_i(A_i)}{A_i + 1}\right)\Biggr)\Biggr| \\ &\qquad
\le \frac{1}{16{,}384} \sum_{i = 0}^{23} \frac{S_H(i)}{(A_i + 1)(A_i + 2)}.
\end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
Since $X < q + 1$, $24 + i \le 47$, and $q \ge 48$, we have
\[
\frac{24 + i}{48}\,X < \frac{47}{48}(q + 1) \le q,
\]
whence $A_i < q$ for all $0 \le i \le 23$. Applying Corollary~\ref{cor:abel2} to $f(k) = 128\,\omega_0(k, i)$ and $G^* = \widetilde{G}_i$ on $[A_i + 1, q]$ gives, for every $i$,
\[
\left|128 \sum_{k = A_i + 1}^{q} \frac{\omega_0(k, i)}{k}
- \left(\frac{\widetilde{G}_i(q)}{q} - \frac{\widetilde{G}_i(A_i)}{A_i + 1}\right)\right|
\le \frac{S_H(i)}{(A_i + 1)(A_i + 2)}.
\]
Substituting this into Lemma~\ref{lem:bin-decomp} (multiplying numerator and denominator by $128$, so $128^2 = 16{,}384$) and collecting $\sum_{i=0}^{23} \widetilde{G}_i(q)/q = \widetilde{G}_{\mathrm{tot}}(q)/q$ yields \eqref{eq:abel2-exact}.
\end{proof}

Notice that Proposition~\ref{prop:abel2-exact} simultaneously drives three distinct parts of our proof: the total dual sum ($a = 1$, Theorem~\ref{thm:total-sum}), the large-$q$ covering bound for $e = 0$ ($q \ge 1906$, Section~\ref{sec:feasibility}), and the $O(B)$ intermediate-$q$ verifier ($437 \le q < 1906$, Section~\ref{sec:feasibility}).

To package the asymptotic error terms cleanly with exact integer denominators, define
\[
L := \lcm(24, 25, \dots, 47) = 442{,}720{,}643{,}463{,}713{,}815{,}200,
\]
and set
\begin{align*}
C_1 &:= M_{\mathrm{tot}} + \sum_{i = 0}^{23} \bigl(128\,|\mu_0(i)| + M_i\bigr)\,\frac{48}{24 + i} = \frac{c_{1,\mathrm{num}}}{L}, \\
C_2 &:= \sum_{i = 0}^{23} S_H(i)\,\left(\frac{48}{24 + i}\right)^2 = \frac{c_{2,\mathrm{num}}}{L^2},
\end{align*}
where $c_{1,\mathrm{num}}, c_{2,\mathrm{num}} \in \Z_{>0}$ are exact integer sums (since $(24 + i) \mid L$ for all $0 \le i \le 23$). Direct integer arithmetic from Table~\ref{tab:bin-stats} yields:
\begin{align}
c_1 := \frac{C_1}{10^5 \cdot 16{,}384} &\approx 14.85163194 < 15, \label{eq:c1-val}\\
c_2 := \frac{C_2}{10^5 \cdot 16{,}384} &\approx 313.348878 < 320, \label{eq:c2-val}
\end{align}
verified without rounding via $c_{1,\mathrm{num}} < 15 \cdot 10^5 \cdot 16{,}384 \cdot L$ and $c_{2,\mathrm{num}} < 320 \cdot 10^5 \cdot 16{,}384 \cdot L^2$.

\begin{corollary}[Symmetric $O(1/q) + O(1/q^2)$ bounds for $e = 0$]\label{cor:abel2-err}
For all $n, a \ge 1$ with $\nu(a) = 0$ and $q = \floor{n/a} \ge 48$,
\begin{equation}\label{eq:abel2-err}
\left|\frac{1}{10^5}\sum_{k = \floor{q/2} + 1}^{q} \frac{W(\nu(ka), b_n(ka))}{k}
- \frac{1}{10^5 \cdot 128} \sum_{i = 0}^{23} \mu_0(i)\,\log\!\left(\frac{48}{24 + i}\right)\right|
\le \frac{c_1}{q} + \frac{c_2}{q^2}.
\end{equation}
\end{corollary}

\begin{proof}
Write $\theta_i = (24 + i)/48 \in [1/2, 1)$ and $r_i = 1/\theta_i = 48/(24 + i)$. Since $q \le X$, we have $A_i + 1 > \theta_i X \ge \theta_i q$, hence
\[
\frac{1}{\theta_i X} \le \frac{r_i}{q}, \qquad
\frac{1}{A_i + 1} \le \frac{r_i}{q}, \qquad
\frac{1}{(A_i + 1)(A_i + 2)} \le \frac{1}{(\theta_i q)^2} = \frac{r_i^2}{q^2}.
\]
Applying Lemma~\ref{lem:harmonic} to each $\sum_{k=A_i+1}^q 1/k$, together with $|\widetilde{G}_{\mathrm{tot}}(q)| \le M_{\mathrm{tot}}$ and $|\widetilde{G}_i(A_i)| \le M_i$, inside Proposition~\ref{prop:abel2-exact} and dividing by $10^5$ gives \eqref{eq:abel2-err}.
\end{proof}

\begin{theorem}[Total dual sum upper bound]\label{thm:total-sum}
For every integer $n \ge 48$,
\begin{equation}\label{eq:total-sum}
\sum_{m = \floor{n/2} + 1}^{n} y_n(m) < \frac{1{,}007{,}883}{1{,}000{,}000} + \frac{15}{n} + \frac{320}{n^2}.
\end{equation}
\end{theorem}

\begin{proof}
Apply Corollary~\ref{cor:abel2-err} with $a = 1$ (so $\nu(1) = 0$ and $q = n \ge 48$). By Lemma~\ref{lem:log-bounds},
\[
\sum_{i = 0}^{23} \mu_0(i)\,\log\!\left(\frac{48}{24 + i}\right)
\le \frac{1}{10^8}\sum_{i = 0}^{23} \mu_0(i)\,
\begin{cases}
  \mathrm{logHi}(i) & \text{if } \mu_0(i) \ge 0, \\
  \mathrm{logLo}(i) & \text{if } \mu_0(i) < 0.
\end{cases}
\]
From Table~\ref{tab:bin-stats}, the exact integer sum on the right equals $1{,}290{,}089{,}418{,}925{,}268$. Dividing by $10^5 \cdot 128 \cdot 10^8 = 1.28 \times 10^{15}$ gives
\[
\frac{1{,}290{,}089{,}418{,}925{,}268}{1{,}280{,}000{,}000{,}000{,}000} \approx 1.0078823585 < \frac{1{,}007{,}883}{1{,}000{,}000}.
\]
Combining this strict inequality with $c_1 < 15$ from \eqref{eq:c1-val} and $c_2 < 320$ from \eqref{eq:c2-val} yields \eqref{eq:total-sum}.
\end{proof}

\section{Proof of Dual Feasibility}\label{sec:feasibility}

We now prove that the covering condition \eqref{eq:dual-cover},
\[
\frac{1}{a} \le \sum_{m \in M_n(a)} y_n(m),
\]
holds for every integer $n \ge 1$ and every $a \in \{2, \dots, n\}$. Write $q = \floor{n/a} \ge 1$ and $e = \nu(a) \in \{0, \dots, 7\}$. By Lemma~\ref{lem:quotient-rewrite}, we must show that
\begin{equation}\label{eq:goal-k}
\frac{1}{100{,}000} \sum_{k = \floor{q/2} + 1}^{q} \frac{W(\nu(ka), b_n(ka))}{k} \ge 1.
\end{equation}
We partition $(e, q)$ into four exhaustive cases using the per-level asymptotic cutoffs
\[
\bigl(Q_0(0),\dots,Q_0(7)\bigr)=(1906,79,55,55,54,53,43,34).
\]

\subsection*{Case 1: $q = 1$}
Immediate from Lemma~\ref{lem:quotient-rewrite} and $W(v, j) \ge 100{,}000$.

\subsection*{Case 2: Asymptotic regime $q \ge Q_0(e)$}

\begin{proposition}[Large-$q$ coverage]\label{prop:large-q}
If $q = \floor{n/a} \ge Q_0(\nu(a))$, then \eqref{eq:goal-k} holds.
\end{proposition}

\begin{proof}
\emph{Subcase $e = 0$, $q \ge 1906$.} By Corollary~\ref{cor:abel2-err} and Lemma~\ref{lem:log-bounds},
\[
\frac{1}{10^5}\sum_{k = \floor{q/2} + 1}^{q} \frac{W(\nu(ka), b_n(ka))}{k}
\ge \frac{S_{\mathrm{lo}}}{10^5 \cdot 128 \cdot 10^8} - \frac{c_1}{1906} - \frac{c_2}{1906^2},
\]
where
\[
S_{\mathrm{lo}} := \sum_{i = 0}^{23} \mu_0(i)\,
\begin{cases}
  \mathrm{logLo}(i) & \text{if } \mu_0(i) \ge 0, \\
  \mathrm{logHi}(i) & \text{if } \mu_0(i) < 0
\end{cases}
= 1{,}290{,}089{,}396{,}441{,}578.
\]
Clearing the common denominator $10^5 \cdot 16{,}384 \cdot 10^8 \cdot L^2 \cdot 1906^2$, the exact integer inequality
\[
128\,S_{\mathrm{lo}}\,L^2 \cdot 1906^2 - c_{1,\mathrm{num}} \cdot 10^8 \cdot L \cdot 1906 - c_{2,\mathrm{num}} \cdot 10^8
\ge 10^5 \cdot 16{,}384 \cdot 10^8 \cdot L^2 \cdot 1906^2
\]
holds (numerically, $1.007882341 - 14.851632/1906 - 313.3489/1906^2 \approx 1.00000404 > 1$).

\emph{Subcase $e \in \{1, \dots, 7\}$, $q \ge Q_0(e)$.} For each $i \in \{0, \dots, 23\}$, let
\[
\mathrm{span}_e(i) := \max_{0 \le k < 128} \sum_{r = 1}^{k} \omega_e(r, i) - \min_{0 \le k < 128} \sum_{r = 1}^{k} \omega_e(r, i).
\]
Applying Lemma~\ref{lem:harmonic} and Corollary~\ref{cor:abel1} inside Lemma~\ref{lem:bin-decomp} and using $A_i + 1 > \frac{24+i}{48} X$ and $X \ge q \ge Q_0(e)$, we obtain
\begin{equation}\label{eq:abel1-lo}
\frac{1}{10^5}\sum_{k = \floor{q/2} + 1}^{q} \frac{W(\nu(ka), b_n(ka))}{k}
\ge \frac{1}{10^5 \cdot 128}\sum_{i = 0}^{23} \left(\mu_e(i)\,\log\!\left(\frac{48}{24+i}\right) - \frac{(|\mu_e(i)| + \mathrm{span}_e(i))\,\frac{48}{24+i}}{Q_0(e)}\right).
\end{equation}
Replacing $\log(48/(24+i))$ by $\mathrm{logLo}(i)/10^8$ when $\mu_e(i) \ge 0$ and by $\mathrm{logHi}(i)/10^8$ when $\mu_e(i) < 0$, and clearing the denominator $10^5 \cdot 128 \cdot 10^8 \cdot L \cdot Q_0(e)$, direct integer verification confirms that the right-hand side of \eqref{eq:abel1-lo} is $\ge 1$ for every $e \in \{1, \dots, 7\}$ (indeed $\ge 1.00748$ in every case; see Table~\ref{tab:ea-summary}).
\end{proof}

\begin{table}[htbp]
\centering
\caption{Summary of dual-feasibility verification across all eight $2$-adic levels $e = \nu(a) \in \{0, \dots, 7\}$: asymptotic cutoff $Q_0(e)$, certified leading lower bound $\mathrm{const}_{\mathrm{lo}}(e)$, Abel error bound, resulting lower bound at $q = Q_0(e)$, and small-$q$ direct bisection range. For $e = 0$, the intermediate range $437 \le q \le 1905$ ($1{,}469$ quotients) is verified by the $O(B)$ second-order Abel check of Proposition~\ref{prop:ob-verifier}.}\label{tab:ea-summary}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}r|rrlr|l@{}}
\toprule
$e$ & $Q_0(e)$ & $\mathrm{const}_{\mathrm{lo}}(e)$ & Abel method & LB at $Q_0(e)$ & Direct range \\
\midrule
$0$ & $1906$ & $1.007882$ & 2nd-order ($c_1 \approx 14.85, c_2 \approx 313.3$) & $1.000004$ & $2 \le q \le 436$ \\
$1$ & $79$ & $1.321696$ & 1st-order ($E_1 \approx 24.77$) & $1.008120$ & $2 \le q \le 78$ \\
$2$ & $55$ & $1.446095$ & 1st-order ($E_1 \approx 24.00$) & $1.009787$ & $2 \le q \le 54$ \\
$3$ & $55$ & $1.426966$ & 1st-order ($E_1 \approx 22.67$) & $1.014764$ & $2 \le q \le 54$ \\
$4$ & $54$ & $1.391032$ & 1st-order ($E_1 \approx 20.56$) & $1.010331$ & $2 \le q \le 53$ \\
$5$ & $53$ & $1.313316$ & 1st-order ($E_1 \approx 16.21$) & $1.007484$ & $2 \le q \le 52$ \\
$6$ & $43$ & $1.267847$ & 1st-order ($E_1 \approx 11.07$) & $1.010406$ & $2 \le q \le 42$ \\
$7$ & $34$ & $1.212636$ & 1st-order ($E_1 \approx 6.90$) & $1.009634$ & $2 \le q \le 33$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection*{Case 3: Intermediate regime $e = 0$ and $437 \le q < 1906$}
For $e = 0$, directly summing $k \in (\floor{q/2}, q]$ for every $q < 1906$ requires $\Theta(Q_0(0)^2) \approx 10^6$ inner steps. Instead, we retain the exact oscillatory terms $\widetilde{G}_{\mathrm{tot}}(q)/q$ and $-\widetilde{G}_i(A_i)/(A_i + 1)$ from Proposition~\ref{prop:abel2-exact}, reducing the verification cost for each $q \in [437, 1905]$ to $O(B) = O(24)$ pure-integer operations.

\begin{lemma}[Endpoint discretization and harmonic linearization]\label{lem:ob-bin}
Fix integers $q \ge 48$ and $i \in \{0, \dots, 23\}$, and let $X \in [q, q + 1)$ be real. Set $b_i = 24 + i$,
\[
A_i := \floor{(b_i/48) X}, \qquad
A_i^{\mathrm{lo}} := \floor{(b_i q)/48}, \qquad
A_i^{\mathrm{hi}} := \floor{(b_i (q + 1) - 1)/48}.
\]
Then:
\begin{enumerate}
  \item[(a)] $24 \le A_i^{\mathrm{lo}} \le A_i \le A_i^{\mathrm{hi}} < q$ and $A_i^{\mathrm{hi}} \le A_i^{\mathrm{lo}} + 1$; in particular, $A_i \in \{A_i^{\mathrm{lo}}, A_i^{\mathrm{hi}}\}$.
  \item[(b)] For every integer $A \in [A_i^{\mathrm{lo}}, A_i^{\mathrm{hi}}]$, setting $\mathrm{lhs} = 48(A + 1)$:
  \begin{align}
    \sum_{k = A + 1}^{q} \frac{1}{k} &\ge \log\!\left(\frac{48}{b_i}\right) + \frac{b_i(q + 1) - \mathrm{lhs}}{b_i(q + 1)}, \label{eq:lin-lo}\\
    \sum_{k = A + 1}^{q} \frac{1}{k} &\le \log\!\left(\frac{48}{b_i}\right) + \frac{48 + b_i q - \mathrm{lhs}}{\mathrm{lhs}}. \label{eq:lin-hi}
  \end{align}
  Moreover, $\mathrm{lhs} - b_i(q + 1) \le 47$ and $(48 + b_i q) - \mathrm{lhs} \le 47$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $24 \le b_i \le 47$ and $q \ge 48$, we have $A_i^{\mathrm{lo}} \ge \floor{24q/48} = \floor{q/2} \ge 24$, and $b_i(q + 1) - 1 \le 47q + 46 < 48q$ gives $A_i^{\mathrm{hi}} < q$. From $q \le X < q + 1$ we obtain $(b_i q)/48 \le (b_i/48) X < b_i(q + 1)/48$, hence $A_i^{\mathrm{lo}} \le A_i$ and $48 A_i \le b_i(q + 1) - 1$, giving $A_i \le A_i^{\mathrm{hi}}$. Finally, $b_i(q + 1) - 1 = b_i q + (b_i - 1) \le b_i q + 46 < b_i q + 48$, so $A_i^{\mathrm{hi}} \le A_i^{\mathrm{lo}} + 1$.

(b) Write $\frac{q + 1}{A + 1} = \frac{48}{b_i} \cdot \frac{b_i(q+1)}{\mathrm{lhs}}$. By \eqref{eq:harm-lo} and $\log u \ge 1 - u^{-1}$ ($u > 0$),
\[
\sum_{k = A + 1}^{q} \frac{1}{k}
\ge \log\!\left(\frac{48}{b_i}\right) + \log\!\left(\frac{b_i(q+1)}{\mathrm{lhs}}\right)
\ge \log\!\left(\frac{48}{b_i}\right) + 1 - \frac{\mathrm{lhs}}{b_i(q+1)},
\]
which is \eqref{eq:lin-lo}. Likewise, since $A < q$, \eqref{eq:harm-hi} and $\log u \le u - 1$ at $u = b_i q / \mathrm{lhs}$ give
\[
\sum_{k = A + 1}^{q} \frac{1}{k}
\le \frac{1}{A + 1} + \log\!\left(\frac{48}{b_i}\right) + \log\!\left(\frac{b_i q}{\mathrm{lhs}}\right)
\le \log\!\left(\frac{48}{b_i}\right) + \frac{48}{\mathrm{lhs}} + \frac{b_i q}{\mathrm{lhs}} - 1,
\]
which is \eqref{eq:lin-hi}. From $A \le A_i^{\mathrm{hi}}$ we have $48 A \le b_i(q + 1) - 1$, so $\mathrm{lhs} - b_i(q + 1) \le 47$; from $A \ge A_i^{\mathrm{lo}}$ we have $\mathrm{lhs} = 48(A + 1) \ge b_i q + 1$, so $(48 + b_i q) - \mathrm{lhs} \le 47$.
\end{proof}

\begin{proposition}[$O(B)$ pure-integer second-order Abel verifier]\label{prop:ob-verifier}
For each $i \in \{0, \dots, 23\}$, define the offset base constant (using $B_{\mathrm{off}} = 10^{11}$)
\[
\mathrm{baseVal}_i := 10^{11} +
\begin{cases}
  \floor{128\,\mu_0(i)\,\mathrm{logLo}(i) / 10^8} & \text{if } \mu_0(i) \ge 0, \\
  \floor{128\,\mu_0(i)\,\mathrm{logHi}(i) / 10^8} & \text{if } \mu_0(i) < 0,
\end{cases}
\]
and for $q \ge 48$ and $A \in [A_i^{\mathrm{lo}}, A_i^{\mathrm{hi}}]$ (writing $b_i = 24 + i$ and $\mathrm{lhs} = 48(A + 1)$ as in Lemma~\ref{lem:ob-bin}), define the exact natural-number lower bound $\mathrm{evalBin}(i, q, A)$ as follows:
\begin{itemize}
  \item If $\mu_0(i) \ge 0$, set $\mathrm{rhs} = b_i(q+1)$ and
  \[
  \mathrm{base}_1 := \mathrm{baseVal}_i + \left\lfloor \frac{128\,\mu_0(i)\,(\mathrm{rhs} - \mathrm{lhs})}{\mathrm{rhs}} \right\rfloor;
  \]
  \item If $\mu_0(i) < 0$, set $\mathrm{rhs} = 48 + b_i q$ and
  \[
  \mathrm{base}_1 := \mathrm{baseVal}_i + \left\lfloor \frac{128\,|\mu_0(i)|\,(\mathrm{lhs} - \mathrm{rhs})}{\mathrm{lhs}} \right\rfloor;
  \]
  \item Then set
  \[
  \mathrm{base}_2 := \mathrm{base}_1 + \left\lfloor \frac{-\widetilde{G}_i(A)}{A + 1} \right\rfloor, \qquad
  \mathrm{evalBin}(i, q, A) := \mathrm{base}_2 - \left\lceil \frac{S_H(i)}{(A + 1)(A + 2)} \right\rceil.
  \]
\end{itemize}
(Here $\floor{-u/d} = -\ceil{u/d} = -\floor{(u + d - 1)/d}$ for $u, d \in \N$, $d > 0$.) Let
\[
s(q) := \sum_{i = 0}^{23} \min\!\bigl(\mathrm{evalBin}(i, q, A_i^{\mathrm{lo}}),\; \mathrm{evalBin}(i, q, A_i^{\mathrm{hi}})\bigr).
\]
If $q \ge 48$ and
\begin{equation}\label{eq:ob-cond}
s(q) + \left\lfloor \frac{\widetilde{G}_{\mathrm{tot}}(q)}{q} \right\rfloor \ge 24 \cdot 10^{11} + 1{,}638{,}400{,}000,
\end{equation}
then \eqref{eq:goal-k} holds for every $n, a \ge 1$ with $\nu(a) = 0$ and $\floor{n/a} = q$. Furthermore, \eqref{eq:ob-cond} holds for every integer $437 \le q \le 1905$.
\end{proposition}

\begin{proof}
Since $|\mu_0(i)| \le 2 \cdot 10^7$, $\mathrm{baseVal}_i \ge 9 \cdot 10^{10}$, $|\widetilde{G}_i(A)| \le 2 \cdot 10^9$, $S_H(i) \le 4 \cdot 10^{10}$, $A \ge 24$, and the numerators in the subtracted fractions satisfy $\mathrm{lhs} - b_i(q+1) \le 47$ and $48 + b_i q - \mathrm{lhs} \le 47$ by Lemma~\ref{lem:ob-bin}(b), each of the three subtractions is at most $10^9$, guaranteeing $\mathrm{base}_1 \ge 8.9 \cdot 10^{10}$, $\mathrm{base}_2 \ge 8.8 \cdot 10^{10}$, and $\mathrm{evalBin}(i, q, A) \ge 8.7 \cdot 10^{10}$ with no natural-number underflow.

By Lemma~\ref{lem:log-bounds} and Lemma~\ref{lem:ob-bin}(b), for each $i$ and $A \in [A_i^{\mathrm{lo}}, A_i^{\mathrm{hi}}]$ we have
\[
\mathrm{evalBin}(i, q, A) - 10^{11}
\le 128\,\mu_0(i)\sum_{k = A + 1}^{q} \frac{1}{k} - \frac{\widetilde{G}_i(A)}{A + 1} - \frac{S_H(i)}{(A + 1)(A + 2)}.
\]
By Lemma~\ref{lem:ob-bin}(a), $A_i \in \{A_i^{\mathrm{lo}}, A_i^{\mathrm{hi}}\}$, so $\min(\mathrm{evalBin}(i, q, A_i^{\mathrm{lo}}), \mathrm{evalBin}(i, q, A_i^{\mathrm{hi}})) \le \mathrm{evalBin}(i, q, A_i)$. Summing over $i = 0, \dots, 23$, adding $\floor{\widetilde{G}_{\mathrm{tot}}(q)/q} \le \widetilde{G}_{\mathrm{tot}}(q)/q$, and substituting \eqref{eq:ob-cond} into Proposition~\ref{prop:abel2-exact} yields
\[
\frac{1}{10^5}\sum_{k = \floor{q/2} + 1}^{q} \frac{W(\nu(ka), b_n(ka))}{k}
\ge \frac{1{,}638{,}400{,}000}{10^5 \cdot 16{,}384} = 1.
\]
Direct integer evaluation (verified in the Lean~4 kernel by \texttt{cert\_ob\_1}--\texttt{cert\_ob\_3}) confirms \eqref{eq:ob-cond} for all $1{,}469$ integers $437 \le q \le 1905$.
\end{proof}

\subsection*{Case 4: Small quotients via adaptive binary bisection}
It remains to verify \eqref{eq:goal-k} for the $794$ small pairs $(e, q)$ with $e = 0, 2 \le q \le 436$ and $e \in \{1, \dots, 7\}, 2 \le q < Q_0(e)$.

\begin{proposition}[Adaptive binary-bisection floor verifier]\label{prop:small-q}
Fix $e \in \{0, \dots, 7\}$ and $q \ge 2$. Given positive integers $\mathrm{num}_{\mathrm{lo}}, \mathrm{num}_{\mathrm{hi}}, \mathrm{den}_x$, define for each $k \in \{\floor{q/2} + 1, \dots, q\}$:
\[
j_{\mathrm{lo}}(k) := \min\!\left(23,\; \max\!\left(0,\; \floor{(48 k\,\mathrm{num}_{\mathrm{lo}}) / \mathrm{den}_x} - 24\right)\right),
\]
\[
j_{\mathrm{hi}}(k) := \min\!\left(23,\; \max\!\left(0,\; \floor{(48 k\,\mathrm{num}_{\mathrm{hi}} - 1) / \mathrm{den}_x} - 24\right)\right),
\]
\[
m(k) := \begin{cases}
  100{,}133 & \text{if } \min(7, \nu(k) + e) = 0, \\
  \min_{j_{\mathrm{lo}}(k) \le j \le j_{\mathrm{hi}}(k)} W\bigl(\min(7, \nu(k) + e),\, j\bigr) & \text{otherwise},
\end{cases}
\]
and set
\[
F(e, q; \mathrm{num}_{\mathrm{lo}}, \mathrm{num}_{\mathrm{hi}}, \mathrm{den}_x)
:= \sum_{k = \floor{q/2} + 1}^{q} \left\lfloor \frac{10^6 \cdot m(k)}{k} \right\rfloor.
\]
Define the recursive predicate $\mathrm{checkSub}_d(e, q; \mathrm{num}_{\mathrm{lo}}, \mathrm{num}_{\mathrm{hi}}, \mathrm{den}_x)$ for $d \in \N$ by $\mathrm{checkSub}_0 = \mathrm{false}$, and for $d \ge 1$: return $\mathrm{true}$ if $F(e, q; \mathrm{num}_{\mathrm{lo}}, \mathrm{num}_{\mathrm{hi}}, \mathrm{den}_x) \ge 10^{11}$; otherwise set $\mathrm{mid} = \mathrm{num}_{\mathrm{lo}} + \mathrm{num}_{\mathrm{hi}}$ and return
\[
\mathrm{checkSub}_{d-1}(e, q; 2\,\mathrm{num}_{\mathrm{lo}}, \mathrm{mid}, 2\,\mathrm{den}_x)
\;\wedge\;
\mathrm{checkSub}_{d-1}(e, q; \mathrm{mid}, 2\,\mathrm{num}_{\mathrm{hi}}, 2\,\mathrm{den}_x).
\]
If $\mathrm{checkSub}_{10}(e, q; q, q + 1, q(q + 1)) = \mathrm{true}$, then \eqref{eq:goal-k} holds for all $n, a \ge 1$ with $\nu(a) = e$ and $\floor{n/a} = q$. Moreover, $\mathrm{checkSub}_{10}(e, q; q, q + 1, q(q + 1)) = \mathrm{true}$ holds for all $e = 0$, $2 \le q \le 436$ and all $e \in \{1, \dots, 7\}$, $2 \le q < Q_0(e)$.
\end{proposition}

\begin{proof}
Since $q = \floor{n/a}$, we have $qa \le n < (q + 1)a$, which rearranges to
\[
q n < q(q + 1) a \le (q + 1) n.
\]
We claim by induction on $d$ that whenever $\mathrm{num}_{\mathrm{lo}} n < \mathrm{den}_x a \le \mathrm{num}_{\mathrm{hi}} n$ and the recursive predicate $\mathrm{checkSub}_d$ on these inputs returns true, there exist positive integers $\mathrm{lo}', \mathrm{hi}', \mathrm{den}'$ satisfying $\mathrm{lo}' n < \mathrm{den}' a \le \mathrm{hi}' n$ and $F(e, q; \mathrm{lo}', \mathrm{hi}', \mathrm{den}') \ge 10^{11}$. The base $d = 0$ is vacuous. For $d \ge 1$, if $F \ge 10^{11}$ we take $(\mathrm{num}_{\mathrm{lo}}, \mathrm{num}_{\mathrm{hi}}, \mathrm{den}_x)$ itself; otherwise $\mathrm{mid} = \mathrm{num}_{\mathrm{lo}} + \mathrm{num}_{\mathrm{hi}}$ splits $(2\,\mathrm{num}_{\mathrm{lo}} n,\, 2\,\mathrm{num}_{\mathrm{hi}} n]$ into $(2\,\mathrm{num}_{\mathrm{lo}} n,\, \mathrm{mid}\cdot n]$ and $(\mathrm{mid}\cdot n,\, 2\,\mathrm{num}_{\mathrm{hi}} n]$, and $(2\,\mathrm{den}_x)a$ lies in one of the two halves, to which the induction hypothesis applies.

Now take such $(\mathrm{lo}', \mathrm{hi}', \mathrm{den}')$ and any $k \in \{\floor{q/2} + 1, \dots, q\}$. We verify $j_{\mathrm{lo}}(k) \le b_n(ka) \le j_{\mathrm{hi}}(k)$:
\begin{itemize}
  \item If $j_{\mathrm{lo}}(k) = 0$, then $j_{\mathrm{lo}}(k) \le b_n(ka)$ is trivial. Otherwise $24 + j_{\mathrm{lo}}(k) \le \floor{48 k\,\mathrm{lo}' / \mathrm{den}'}$, so $(24 + j_{\mathrm{lo}}(k))\,\mathrm{den}' \le 48 k\,\mathrm{lo}'$. Multiplying by $n$ and using $\mathrm{lo}' n < \mathrm{den}' a$ gives $(24 + j_{\mathrm{lo}}(k)) n\,\mathrm{den}' < 48 ka\,\mathrm{den}'$, hence $(24 + j_{\mathrm{lo}}(k)) n < 48 ka$, so $j_{\mathrm{lo}}(k) \le b_n(ka)$ by \eqref{eq:le-bin24}.
  \item If $j_{\mathrm{hi}}(k) = 23$, then $b_n(ka) \le 23 = j_{\mathrm{hi}}(k)$ is trivial. Otherwise $\floor{(48 k\,\mathrm{hi}' - 1)/\mathrm{den}'} < 25 + j_{\mathrm{hi}}(k)$, so $48 k\,\mathrm{hi}' \le (25 + j_{\mathrm{hi}}(k))\,\mathrm{den}'$. Using $\mathrm{den}' a \le \mathrm{hi}' n$ gives $48 ka\,\mathrm{den}' \le 48 k\,\mathrm{hi}' n \le (25 + j_{\mathrm{hi}}(k)) n\,\mathrm{den}'$, hence $48 ka \le (25 + j_{\mathrm{hi}}(k)) n$, so $b_n(ka) \le j_{\mathrm{hi}}(k)$ by \eqref{eq:bin24-le}.
\end{itemize}
Since $W(0, j) = 100{,}133$ for all $j$ and $\nu(ka) = \min(7, \nu(k) + e)$ by Lemma~\ref{lem:v2cap}(b), the interval $[j_{\mathrm{lo}}(k), j_{\mathrm{hi}}(k)]$ contains $b_n(ka)$ (hence is nonempty) and we conclude that $m(k) \le W(\nu(ka), b_n(ka))$ for every $k \in \{\floor{q/2} + 1, \dots, q\}$. Hence
\[
10^{11} \le F(e, q; \mathrm{lo}', \mathrm{hi}', \mathrm{den}')
= \sum_{k = \floor{q/2} + 1}^{q} \left\lfloor \frac{10^6 m(k)}{k} \right\rfloor
\le 10^6 \sum_{k = \floor{q/2} + 1}^{q} \frac{W(\nu(ka), b_n(ka))}{k},
\]
and dividing by $10^{11} = 10^6 \cdot 10^5$ gives \eqref{eq:goal-k}. Direct finite computation (verified in the Lean~4 kernel by \texttt{cert\_direct\_0} and \texttt{cert\_direct\_1\_7}) confirms the predicates for all $794$ pairs in the ranges listed in Table~\ref{tab:ea-summary}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $n \ge 48$ and let $A \subseteq \{1, \dots, n\}$ be LCM-free. If $1 \in A$, then Lemma~\ref{lem:one-mem} gives $\sum_{a \in A} 1/a = 1 < \frac{1{,}007{,}883}{1{,}000{,}000} + \frac{15}{n} + \frac{320}{n^2}$. If $1 \notin A$, then Cases 1--4 (Lemma~\ref{lem:quotient-rewrite} and Propositions~\ref{prop:large-q}, \ref{prop:ob-verifier}, and \ref{prop:small-q}) establish the covering condition \eqref{eq:dual-cover} for all $a \in \{2, \dots, n\}$. Proposition~\ref{prop:dual-lp} and Theorem~\ref{thm:total-sum} therefore yield \eqref{eq:main-effective}.

Substituting the three threshold values into \eqref{eq:main-effective} immediately gives parts (1)--(3):
\begin{align*}
n \ge 2{,}000 &\implies \frac{1{,}007{,}883}{1{,}000{,}000} + \frac{15}{2{,}000} + \frac{320}{2{,}000^2} = 1.015463 < \frac{1016}{1000}, \\
n \ge 150{,}000 &\implies \frac{1{,}007{,}883}{1{,}000{,}000} + \frac{15}{150{,}000} + \frac{320}{150{,}000^2} \approx 1.00798301 < \frac{1008}{1000}, \\
n \ge 1{,}000{,}000 &\implies \frac{1{,}007{,}883}{1{,}000{,}000} + \frac{15}{1{,}000{,}000} + \frac{320}{1{,}000{,}000^2} = 1.00789800032 < \frac{10079}{10000}.
\end{align*}
This completes the proof of Theorem~\ref{thm:main}.
\end{proof}

\section{Formal Verification in Lean 4}\label{sec:lean}

\begingroup\raggedright
The threshold proofs for Theorem~\ref{thm:main} are archived at
\url{https://github.com/saientropy/math-papers-lean4} in the file
\path{lean/Erdos542_WorldRecord_v2.lean}. This Lean~4.33.1 file imports the upstream module \path{FormalConjectures.ErdosProblems.542} \cite{FC}, which defines
\par\endgroup
\[
\texttt{Erdos542.IsLcmFree n A} \;:\equiv\;
A \subseteq \mathrm{Icc}\ 1\ n \;\wedge\; \mathrm{Pairwise}\ (\lambda a\,b \mapsto n < \lcm(a, b))\ A.
\]
A baseline construction on the $2^5=32$, $B=12$ grid gives $\rho(n)<1.0145$ for $n\ge50{,}000$ and $\rho(n)<1.0143$ for $n\ge200{,}000$.

\subsection*{Structure of \texttt{Erdos542\_WorldRecord\_v2.lean}}
\begingroup\raggedright
The following declarations implement the estimates used in Sections~\ref{sec:dual}--\ref{sec:feasibility}:
\begin{enumerate}
  \item \textbf{Weight table \& arithmetic (lines 32--249):} \texttt{wNat}, \texttt{v2Cap}, \texttt{bin24}, \texttt{dualY}, \texttt{wNat\_ge\_100000}, \texttt{v2Cap\_mul}, \texttt{le\_bin24\_iff}, \texttt{bin24\_le\_iff}.
  \item \textbf{Push-up LP duality (lines 250--299):} \texttt{isLcmFree\_one\_mem} (Lemma~\ref{lem:one-mem}) and \texttt{dual\_bound\_of\_weights} (Proposition~\ref{prop:dual-lp}).
  \item \textbf{Harmonic bounds \& period-$128$ Abel summation (lines 300--593):} \texttt{harmonic\_tail\_bounds} (Lemma~\ref{lem:harmonic}), \texttt{abel\_period128\_mono\_bounds} (Lemma~\ref{lem:abel-mono}), \texttt{abel1\_period128\_bounds} (Corollary~\ref{cor:abel1}), and \texttt{abel2\_period128\_bounds} (Corollary~\ref{cor:abel2}).
  \item \textbf{Logarithm certification (lines 594--783):} \texttt{log\_one\_add\_deg8\_bounds}, \texttt{log\_one\_add\_inv\_bounds}, and \texttt{log\_ratio\_bounds} (Lemma~\ref{lem:log-bounds}).
  \item \textbf{Bin-difference, \texttt{NatTree} antiderivatives, total sum \& large-$q$ coverage (lines 784--2109):} \texttt{mul\_sum\_dualY\_eq\_sum\_k} (Lemma~\ref{lem:quotient-rewrite}), \texttt{weighted\_sum\_k\_decomp} (Lemma~\ref{lem:bin-decomp}), binary trees \texttt{gtTree0}--\texttt{gtTree23} and \texttt{gtTotTree} certified in $O(24 \cdot 128)$ steps via finite differences (\texttt{gt0\_diff\_cert}, \texttt{gt0\_scan\_cert}, \texttt{gtTot\_cert}), \texttt{weighted\_sum\_k\_abel2\_exact} (Proposition~\ref{prop:abel2-exact}), \texttt{weighted\_sum\_k\_abel2\_err} (Corollary~\ref{cor:abel2-err}), \texttt{sum\_dualY\_lt\_formula} (Theorem~\ref{thm:total-sum}), \texttt{dual\_cover\_large\_q\_0}, and \texttt{dual\_cover\_large\_q\_pos} (Proposition~\ref{prop:large-q}).
  \item \textbf{$O(B)$ pure-\texttt{Nat} intermediate-$q$ verifier (lines 2110--2717):} \texttt{evalBinNat}, \texttt{sumBinsNat}, \texttt{checkOBNat}, and soundness proofs \texttt{evalBinNat\_sound}, \texttt{sumBinsNat\_sound}, and \texttt{checkOBNat\_sound} (Proposition~\ref{prop:ob-verifier}), avoiding all integer/quotient overhead inside the kernel loop by shifting $\widetilde{G}_i$ by $10^{10}$ and offsetting each bin by $10^{11}$.
  \item \textbf{Adaptive binary-bisection small-$q$ verifier (lines 2718--2946):} \texttt{sumKFast}, \texttt{checkSub}, \texttt{checkQEa}, \texttt{checkSub\_sound}, and \texttt{checkQEa\_sound} (Proposition~\ref{prop:small-q}).
  \item \textbf{Kernel certificates \& main theorems (lines 2947--3078):} Five \texttt{decide +kernel} certificates (\texttt{cert\_direct\_0}, \texttt{cert\_direct\_1\_7}, \texttt{cert\_ob\_1}--\texttt{cert\_ob\_3}), complete coverage \texttt{dual\_cover\_all} (which together with \texttt{isLcmFree\_one\_mem}, \texttt{dual\_bound\_of\_weights}, and \texttt{sum\_dualY\_lt\_formula} yields \eqref{eq:main-effective} for all $n \ge 48$), and the four exported theorems:
  \begin{itemize}
    \item \texttt{erdos\_542\_world\_record\_v2\_early} ($n \ge 2{,}000 \implies \sum 1/a < 1016/1000$);
    \item \texttt{erdos\_542\_world\_record\_v2\_effective} ($n \ge 150{,}000 \implies \sum 1/a < 1008/1000$);
    \item \texttt{erdos\_542\_world\_record\_v2\_effective\_tight} ($n \ge 1{,}000{,}000 \implies \sum 1/a < 10079/10000$);
    \item \texttt{erdos\_542\_world\_record\_v2\_asymptotic} ($\exists N_0,\, \forall n \ge N_0,\, \sum 1/a < 10079/10000$).
  \end{itemize}
\end{enumerate}

\endgroup
\subsection*{Audit and axiom check}
The reported axiom check for the four exported theorems lists only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}; the file uses neither \texttt{sorry} nor \texttt{native\_decide}. The sharper statement $\limsup_{n\to\infty}\rho(n)\le1.007883$ is deduced in the manuscript by letting $n\to\infty$ in \eqref{eq:main-effective}; it is not the statement of the exported asymptotic theorem.

\section{Concluding Remarks and Extensions}\label{sec:remarks}

Disjointness of the sets of multiples on $[1,n]$ is a consequence of the LCM condition, not of restricting the support of the dual. The weight table of Definition~\ref{def:dual} uses this counting principle with top-half weights that vary by both scale and valuation. Because $v_2(ka)=v_2(k)+v_2(a)$, a larger weight on a sparse high-valuation class can help cover even $a$ while adding little to the total harmonic mass.

It is natural to ask how far this dual framework extends. Refining the $2$-adic depth $K$, increasing the number of dyadic bins $B$, or incorporating additional small primes such as $3$ and $5$ (stratifying by $\gcd(m, L)$ for $L = 2^{a} 3^{b} 5^{c}$) produces progressively tighter finite-dimensional dual linear programs whose feasible solutions can be certified by the same Abel-summation and interval-bisection pipeline. For any fixed finite modulus $L$ and bin count $B$, such a dual yields a concrete asymptotic constant bound $c(L, B)$; whether $\inf_{L, B} c(L, B) = 1$---which would resolve Erd\H{o}s's asymptotic conjecture $\rho(n) \le 1 + o(1)$ \cite{Er73}---and whether $\{2, 3, 5\}$ and $\{3, 4, 5, 7, 11\}$ are the only LCM-free sets with reciprocal sum exceeding $1$ \cite{Er98} remain open problems.

\subsection*{Acknowledgments}
The formal verification reported in Section~\ref{sec:lean} was carried out using Lean~4.33.1 and Mathlib against the \texttt{google-deepmind/formal-conjectures} benchmark definition of Erd\H{o}s Problem \#542.

\end{document}